\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{19,67,103}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Stability and inverse stability for the lonely runner problem near dilated arithmetic progressions},pdfauthor={Luca Pezzullo},pdfsubject={Distribution modulo one and the measure of strictly lonely times},pdfkeywords={lonely runner conjecture, arithmetic progressions, inverse stability, sieves}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\Z}{\mathbb Z}
\newcommand{\kap}{\kappa}
\newcommand{\ep}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Stability and inverse stability for the lonely runner problem near dilated arithmetic progressions\par}
\vspace{12pt}
{\large Luca Pezzullo\par}
\vspace{3pt}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
December 29, 2026
\end{center}
\begingroup\small
\noindent\textit{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT. AI systems contributed to the mathematical constructions, the proofs and their internal review, the design, implementation and execution of computational checks, and the drafting, translation and revision of the manuscript. The proofs require no computer assistance.
\par\medskip
\noindent\textbf{Abstract.}
Let $V$ consist of $m-1$ distinct positive integers obtained by replacing $r$ entries of $\{D,2D,\ldots,(m-1)D\}$. We prove the lonely runner bound $1/m$ whenever $700r\le m$, uniformly in the positive integer $D$ and without any upper bound on the new speeds. The inequality is strict if some speed is not divisible by $D$. Let $\rho$ be the measure of times at which all distances to the nearest integer exceed $1/m$. In the same range we prove $r\ll m\sqrt{\rho}+L(m)$ for an explicit function $L(m)=m^{o(1)}$. Thus for every fixed $\varepsilon>0$ the infimum of $\rho$ has order $(r/m)^2$ throughout $m^\varepsilon\le r\le m/700$ for large $m$. The lower bound uses a count of shifted rational times at missing indices and a sieve on pairs of integers. Doubling the last $r$ entries gives the matching upper bound.
\par\medskip
\noindent\textit{MSC 2020.} Primary 11J71. Secondary 11B25, 11N35.\par
\noindent\textit{Keywords.} Lonely runner conjecture, arithmetic progressions, inverse stability, distribution modulo one, sieve methods.
\par\endgroup

\section{Introduction and results}
For $t\in\T$ write $\|t\|$ for the distance to the nearest integer. Let $\mu$ be normalized Lebesgue measure on this circle. For a set $V$ of $m-1$ distinct positive integers, $m\ge2$, put
\[
 M(V)=\max_{t\in\T}\min_{v\in V}\|vt\|,\qquad
 \rho_m(V)=\mu\{t\in\T:\min_{v\in V}\|vt\|>1/m\}.
\]
The lonely runner conjecture in its integer formulation asserts $M(V)\ge1/m$. We call $V$ tight if equality holds. By continuity, $M(V)>1/m$ is equivalent to $\rho_m(V)>0$.

Write $[n]=\{1,\ldots,n\}$ and $D[n]=\{Da:a\in[n]\}$. For a positive integer $D$ let
\[
 r=|V\setminus D[m-1]|,\qquad \delta=r/m,\qquad \rho=\rho_m(V).
\]
We measure distance from the \emph{specified} progression. In particular, an inserted speed need not be a multiple of its step.

\begin{theorem}[Finite stability]\label{th:finite}
If $700r\le m$, then $M(V)\ge1/m$. The inequality is strict if $D\nmid v$ for some $v\in V$, or if $Da\notin V$ for some $a\in[m-1]$ coprime to $m$. For prime $m$ the only tight set in this range is $D[m-1]$.
\end{theorem}

Let $\omega(n)$ count distinct prime factors, with $\omega(1)=0$, and define
\begin{equation}\label{eq:L}
 L(m)=(1+\log(2m))^2+\max_{1\le n\le m}2^{\omega(n)} .
\end{equation}
All logarithms are natural. We have $L(m)=m^{o(1)}$, since $\omega(n)!\le n$.

\begin{theorem}[Inverse stability]\label{th:inverse}
There is an absolute constant $C$ such that, for $700r\le m$,
\begin{equation}\label{eq:inv}
 r\le C\big(m\sqrt{\rho}+L(m)\big).
\end{equation}
\end{theorem}

\noindent The square root in \eqref{eq:inv} is sharp. In Section~\ref{sec:examples} we show that for each $1\le r\le m/700$ and each $D$ there is a set at distance $r$ with $\rho\le 2(r/m)^2$. Consequently, for $2C L(m)\le r\le m/700$ the infimum of $\rho$ over all sets at distance $r$ is of order $(r/m)^2$, with absolute implied constants. The constant $C$ in Theorem~\ref{th:inverse} is not evaluated here.

The progression itself is tight. Two of the $m$ points $0,Dt,\ldots,(m-1)Dt$ have circular distance at most $1/m$, and $t=1/(Dm)$ attains the bound. Removing one speed increases the strict measure by at most $2/m$. Thus $\rho\le2r/m$, and Theorem~\ref{th:inverse} gives
\[
 \rho\longrightarrow0\quad\Longleftrightarrow\quad r=o(m)
 \qquad(m\to\infty,\ 700r\le m),
\]
even when $D$ varies. Section~\ref{sec:examples} gives tight examples with $r=1$, so a lower bound by a positive multiple of $\delta^2$ cannot hold for all positive $r$.

\subsection{Related results}
Goddyn and Wong~\cite[Theorem 2.3]{GW} characterized tightness after multiplying one entry of $[m-1]$ by an integer. Zhang~\cite[Theorem 1.2]{Z} treated general one-entry replacements. For step one, Alvarez~\cite{A} gives a classification with unrestricted inserted speeds. The first version covers $256r\le m$ and the project's second version states $29r\le m$. Both ranges contain ours. If all speeds are divisible by $D$, division by $D$ preserves both $M$ and $\rho$. The extra issue for the finite bound is to handle speeds outside this sublattice. We give a proof independent of the classification and obtain a quantitative estimate for the measure.

Dumitru and Nacu~\cite[Theorems 1.2 and 1.3]{DN} prove a stability theorem when all but $o(m)$ speeds are at most $2m$ and a replacement theorem near the progressions of steps one and two under the height bound $7m/3$. Section~\ref{sec:long} combines their stability theorem with Theorem~\ref{th:finite}. The earlier denominator bound in~\cite[Theorem 1.2]{P} gives a rational witness of denominator $O_b(Dm\log m)$ under $\max V\le Dm^b$ and $r\le\eta_b m/\log m$ for fixed $b\ge2$ and large $m$. Here we allow arbitrary heights and study the Lebesgue measure of strict witnesses. We make no assertion about their least denominator.

\subsection{Outline}
We match a missing index $a$ to a small multiple of $Da$ when possible. For the unmatched indices, shifted fractions with denominator $Da$ give a finite lower bound on $\rho$. The shift at a matched index depends on its least available multiplier. This choice bounds how often matched speeds can obstruct an unmatched index. For inverse stability we change the shift and group matched indices by their distance from $m$. A count on each scale forces a positive density on one short interval. A second count on that interval removes small multipliers by congruences and bounds large ones by summing the lengths of their forbidden intervals.

\section{Matching and shifted rational times}\label{sec:match}
Put $H=\{a\in[m-1]:Da\notin V\}$ and $F=V\setminus D[m-1]$. Both have size $r$. We call the elements of $H$ holes and those of $F$ insertions. For $a\in H$ with $a>m/2$ take the least integer $k_a$ satisfying
\begin{equation}\label{eq:k}
 Dk_a a\in F,\qquad 2\le k_a<\frac{m}{m-a},
\end{equation}
if one exists, and match $a$ to $Dk_a a$. Denote the unmatched holes by $G$ and put $g=|G|$, $\eta=g/m$.

\newpage
The matched insertions are distinct and none is divisible by $Dm$. Indeed, if $a<a'\le m$ and $a'\mid ka$, then
\[
 k\ge\frac{a'}{(a,a')}\ge\frac{a'}{a'-a}\ge\frac{m}{m-a},
\]
where $(a,a')$ denotes the greatest common divisor. Hence there are exactly $g$ unmatched insertions, including every speed not divisible by $D$. If $g=0$, the time $1/(Dm)$ already proves the weak bound. Our first goal is the following estimate.
\begin{proposition}\label{pr:free}
If $700r\le m$ and $g>0$, then $\rho>10^{-10}\eta^{41/20}$.
\end{proposition}

\subsection{The intervals}
Write $\kap(q)=q/\ph(q)$, where $\ph$ is Euler's totient. For each $q\in H$, take $j_0$ uniform on the units modulo $q$, $u$ uniform modulo $D$, and $s$ uniform on $[1,2]$, independently. Use the sole residue class for $q=1$. Put
\begin{equation}\label{eq:test}
 j=j_0+u q,\qquad t=\frac{j}{Dq}-\frac{\lambda s}{mDq},
 \qquad \lambda_0(q)=\min\{1/2,(m-q)/m\}.
\end{equation}
For now take $\lambda=\lambda_0(q)$ on $G$ and $\lambda=1/k_q$ elsewhere. Later we also use $\lambda=1/2$ at matched holes. In every case $\lambda_0(q)\le\lambda\le1/2$. Let $P_q$ be the probability of strict success for the initial choice. Equalities affect only finitely many $s$ for each $j$.

Distinct centers for different $q,q'$ are at circular distance at least $1/(Dqq')$, since multiplying by $D$ gives fractions with distinct reduced denominators. At fixed $q$ the separation is at least $1/(Dq)$. The shifts are all to the left by at most $1/(mDq)$, so the intervals are disjoint. Each has length $\lambda/(mDq)$, and there are $D\ph(q)$ of them for each $q$. Consequently
\begin{equation}\label{eq:mass}
 \rho\ge\sum_{q\in H}\frac{\lambda P_q}{m\kap(q)} .
\end{equation}
This holds for any one of the indicated choices at each hole, with its corresponding probability.

\subsection{Two types of failure}
A speed $v$ violates the weak inequality precisely when, for some $z\in\Z$,
\begin{equation}\label{eq:h}
 |h-sX|<c,\qquad h=jv-zDq,\quad X=\lambda v/m,\quad c=Dq/m .
\end{equation}
We distinguish the integer $h=0$ from all other integers, including nonzero multiples of $Dq$.

\begin{lemma}\label{le:nonzero}
For a fixed $v$, the probability of a violation with $h\ne0$ is at most $4\kap(q)/m$. For $v=Dka$ it is at most $4\kap(q/d)/m$ with $d=(a,q)$.
\end{lemma}
\begin{proof}
Put $l=(v,Dq)$. Each possible $h$ is a multiple of $l$ and gives at most $l$ choices of $j$ modulo $Dq$. If $X\le c$, at each $s$ there are at most
$(sX+c+(c-sX)_+)/l\le3c/l$ nonzero multiples in the interval. If $X>c$, only positive multiples occur. On writing $y=h-sX$, the sum of the lengths in $s$ is at most
\[
 \frac1X\int_{-c}^c\frac{2X+y}{l}\dd y=\frac{4c}{l},
\]
since $h\le2X+y$ at fixed $y$. Multiplying by $l/(D\ph(q))$ proves the first assertion. In the second, cancel $Dd$ throughout \eqref{eq:h} and apply the same argument with speed $ka/d$, step one and modulus $q/d$. Reduction of units modulo $q$ to units modulo $q/d$ is uniform by the Chinese remainder theorem.
\end{proof}

For an insertion write $v/D=A/B$ in lowest terms, so $B\mid D$. The condition $h=0$ requires $q\mid A$ and $B\mid j$, since $(j,q)=1$. Then $(q,B)=1$ and the violation requires $s\lambda(A/q)<B$. If $B=1$ this is impossible. Indeed $A/q\ge2$ when $q\le m/2$. At larger unmatched $q$ it is at least $m/(m-q)$, and at matched $q$ it is at least $k_q$ by minimality.

Call an insertion with $B>1$ relevant at $q$ if $q\mid A$ and $\lambda_0(q)A/q<B$. Write
\[
 p_q=\prod_{v\ \mathrm{relevant\ at}\ q}(1-1/B_v).
\]
Empty products are one.
\begin{lemma}\label{le:prod}
At each fixed $j_0,s$ the fraction of $u$ avoiding all violations by insertions with $h=0$ is at least $p_q$. Moreover,
\begin{equation}\label{eq:p}
 \sum_{1\le q<m}-\log p_q\le 2g .
\end{equation}
\end{lemma}
\begin{proof}
For each relevant $v$ it suffices to impose $B_v\nmid j$. For primes dividing $D$ but not $q$, the residues of $j$ modulo the full prime powers in $D$ are independent and uniform. The conditions are decreasing in the resulting independent truncated valuations. Their joint probability is at least the product of the individual probabilities. To see this, two decreasing functions of one variable have nonnegative covariance by averaging the product of their differences on two independent copies. Conditioning on one variable and inducting proves the same fact for several variables. Iterate with products of indicators.

For a fixed insertion the integer $k=A/q>A/m$ is coprime to $B$. If $q\le m/2$ then $k<2B$, and if $q>m/2$ then $k<A/m+B$. When $A/m\le B$ all choices are in $(0,2B)$. Otherwise the first case is impossible, since $k\ge2A/m$, and an interval of length $B$ suffices. Thus at most $2\ph(B)$ moduli occur. Since $\ph(B)\log(1+1/(B-1))\le1$, summation over at most $g$ insertions proves \eqref{eq:p}.
\end{proof}

\subsection{The retained speeds}
For a retained speed $Dw$ with $w=kq$ we have $q\le m/2$, $\lambda=1/2$ and $k\ge2$. The displacement $ks/(2m)$ lies in $[1/m,1-1/m]$. For every other $w$ the residue of $j_0w$ modulo $q$, measured in units of $1/q$, decreases by $s\lambda w/m<1$. Only residue one can fail. For $q>1$ let $w_*$ be the unique representative of $j_0^{-1}$ in $[m-q,m)$. It is enough that
\begin{equation}\label{eq:w}
 w_*\le (m-q)/(s\lambda).
\end{equation}
This representative is uniform among the integers coprime to $q$ in that interval.

In a half-open interval of length $Y$ the number of integers coprime to $q$ differs from $Y/\kap(q)$ by at most $2^{\omega(q)}$, by inclusion-exclusion. The corresponding probability error is
\begin{equation}\label{eq:eps}
 \ep_q=2^{\omega(q)}/\ph(q)\le\sqrt{30/q}.
\end{equation}
In $2^{\omega(q)}\kap(q)/\sqrt q$ only the primes $2,3,5$ can give factors exceeding one, with product at most $\sqrt{30}$.

\begin{lemma}\label{le:core}
For $\lambda=\lambda_0(q)$ the probability that all retained speeds satisfy the weak bound is at least
\[
 h_m=2\log 2-1-\sqrt{120/m}.
\]
It is also at least $1/5$ if $m\ge700$. For $q>m/2$ and $\lambda=1/k$ with $2\le k<m/(m-q)$ it is at least
\begin{equation}\label{eq:matched}
 (k\log 2-1)(m-q)/q-\ep_q .
\end{equation}
\end{lemma}
\begin{proof}
For $q\le m/4$, $s\le3/2$ suffices, including $q=1$. For $m/4<q\le m/2$ the fraction of interval length allowed by \eqref{eq:w} is $\min(1,(m-q)(2/s-1)/q)$. For $q>m/2$ with $\lambda=\lambda_0(q)$ it is $(m/s-m+q)/q$. Both are at least $2/s-1$. Integrate and use \eqref{eq:eps}. With $\lambda=1/k$ the fraction is $(k/s-1)(m-q)/q$, between zero and one, giving \eqref{eq:matched}.

For the uniform bound take $q>m/4\ge175$ and write $b=m-w_*$, $u'=b/q$. The upper endpoint for $s$ in \eqref{eq:w} is at least $2q/(2q-b)$, by direct comparison on either side of $q=m/2$. Thus the conditional probability is at least $u'/(2-u')$. For $l\mid q$, the sum of $b/q-1/2$ over $1\le b\le q$ with $b\equiv m\bmod l$ is $b_0/l-1/2$, where $1\le b_0\le l$ is the first such integer. Inclusion-exclusion gives $\E u'\ge(1-\ep_q)/2$. Convexity now gives a probability at least $(1-\ep_q)/(3+\ep_q)$. If $\omega(q)\le3$ then $\ep_q\le30/q$. Otherwise $\ep_q\le16/\ph(210)=1/3$, since each further prime factor only decreases this upper bound. This proves the claim.
\end{proof}

\section{Proof of finite stability}\label{sec:finite}
\subsection{Selecting an unmatched modulus}
Assume, contrary to Proposition~\ref{pr:free}, that $g>0$ and $\rho\le10^{-10}\eta^{41/20}$. In particular $m\ge700$. Call a hole bad if $P_q>10^{-5}\kap(q)\eta^{1/20}$. For $b$ bad holes the sum of their $\lambda$ is at least $b^2/(2m)$, by the distinct distances $m-q$, since $b\le m/700$. By \eqref{eq:mass} this gives $b\le g/200$, using $2\cdot10^{-5}<1/200^2$. Write $G'$ for the remaining unmatched holes and set
\[
 L_0=4/700+10^{-5},\qquad R=\min_{q\in G'}\kap(q)/p_q .
\]
For each $q\in G'$ and any lower bound $h$ for the probability in Lemma~\ref{le:core}, Lemmas~\ref{le:nonzero} and~\ref{le:prod} give
\begin{equation}\label{eq:first}
 h p_q\le 4r\kap(q)/m+P_q\le L_0\kap(q).
\end{equation}
By \eqref{eq:p} the geometric mean of the $p_q$ on $G'$ is at least $e^{-400/199}>2/15$. Choose $q'$ maximizing $p_{q'}$ there.

Let $N_i$ be the product of the first $i$ primes and $K_i=\kap(N_i)$. A number with at most $i$ prime factors counted without multiplicity has $\kap\le K_i$. First \eqref{eq:first} with $h=1/5$ gives $\kap(q')>4.65>K_4$, hence $q'\ge2310$. We can now use $h=0.272$ by the interval count in Lemma~\ref{le:core}, since $2\log 2-1>0.386$ and $\ep_{q'}\le\sqrt{30/2310}<0.114$ (for $q'\le m/4$ use $1/2$). This gives $\kap(q')>6.33>K_7$, hence $m>q'\ge N_8=9699690$. Now $h_m>0.38$ and
\[
 \kap(q')>\frac{(2/15)\,0.38}{L_0}>8.85>K_{24}.
\]
It follows that $m>N_{25}>10^{32}$ and $R\ge h_m/L_0>66$. For the numerical comparisons, multiplication up to the prime $89$ gives $K_{24}<8.226$. Six terms of the series for $4\operatorname{arctanh}(1/3)$ suffice for the logarithm bound. At $z=400/199$ the exponential series through degree $12$ plus $z^{13}/(13!(1-z/14))$ is less than $15/2$.

\subsection{Moment bounds}
For a positive integer $j$ define $f_j$ multiplicatively, supported on squarefree integers, with $f_j(p)=(p/(p-1))^j-1$. Then
\begin{equation}\label{eq:moments}
 \kap(a)^j=\sum_{l\mid a}f_j(l),\qquad
 \sum_{a\le m}\kap(a)^j\le m C_j,\qquad
 C_j=\prod_p(1+f_j(p)/p).
\end{equation}
The inequality follows by counting multiples. We use
\[
 C_1<2,\qquad C_4<34.526,\qquad C_{20}<2\cdot10^{11}.
\]
Indeed, for $p>100$ the mean value theorem gives $f_j(p)\le j(101/100)^{j-1}/(p-1)$. The logarithm of the tail is at most $z_j=j(101/100)^{j-1}/100$, by telescoping over all integers above $100$. Multiplying the factors for $p\le100$ by $(1-z_j)^{-1}$ bounds the three products by $1.960$, $34.526$ and $1.740\cdot10^{11}$, respectively.

We record a local version. Put $U_0=2(1+\log m)$. For $j=2,4$,
\begin{equation}\label{eq:f}
 \sum_{l\le m} f_j(l)\le\left(\sum_{l\le m} f_1(l)\right)^j\le U_0^j .
\end{equation}
Group the tuples in the power by their least common multiple. Those with least common multiple $l\le m$ have total weight $f_j(l)$ by the local factors. Also $f_1(l)\le\kap(l)/l$ and
$\sum_{l\le m}\kap(l)/l=\sum_{d\le m}(f_1(d)/d)\sum_{b\le m/d}1/b\le C_1(1+\log m)$.
In particular for an interval $I$ of length $Y$ in $[0,m]$, counting positive multiples gives
\begin{equation}\label{eq:local}
 \sum_{a\in I,\ a\ge1}\kap(a)^2\le C_2 Y+U_0^2\ll Y+L(m).
\end{equation}

Since $\kap(q)\ge R p_q$ on $G'$, the arithmetic-geometric mean inequality yields
\[
 (199g/200)(R/8)^{20}\le\sum_{q\in G'}\kap(q)^{20}\le2\cdot10^{11}m.
\]
Writing $C_*=(200/199)\,2\cdot10^{11}\,8^{20}$ and using $R>66$, we obtain
\begin{equation}\label{eq:R}
 \eta R\le C_*/66^{19}<10^{-5},\qquad R\eta^{1/20}\le C_*^{1/20}<30 .
\end{equation}

\subsection{The cost of matched insertions}
Temporarily set aside all bad matched holes and those with $p_a<0.97$. There are at most $68g$ in all by \eqref{eq:p} and $-\log(0.97)>0.03$. At every remaining matched hole $a$ use its own test with $\lambda=1/k_a$. The argument of \eqref{eq:first} and \eqref{eq:matched} give, with $k=k_a$,
\[
 p_a\left((k\log 2-1)\frac{m-a}{a}-\ep_a\right)\le L_0\kap(a).
\]
Since $\ep_a\le\sqrt{60/m}<10^{-12}$, setting $\theta=0.0154$ gives
\begin{equation}\label{eq:distance}
 (k\log 2-1)\frac{m-a}{a}
 \le (L_0/0.97+10^{-12})\kap(a)<0.386\,\theta\kap(a).
\end{equation}

Fix $q\in G'$ realizing $R$. For $Dka$ to violate its test, $h$ in \eqref{eq:h} must be nonzero. After division by $D$ it is a multiple of $d=(a,q)$. Thus
\[
 d<(q+ka)/m<1+k,\qquad d<1+\frac a{m-a}=\frac m{m-a},
\]
using \eqref{eq:k} and $2\lambda\le1$. In particular $k\ge d$. By \eqref{eq:distance} necessary conditions are
\begin{equation}\label{eq:cond}
 m-a\le \theta w_d m\kap(a),\qquad m-a<m/d,\qquad
 w_d=\frac{0.386}{0.693\max(2,d)-1}.
\end{equation}
Let $S$ sum $\kap(q/d)$ over the remaining matched holes satisfying \eqref{eq:cond}.

The order of subtraction matters here. First remove failures from all matched insertions, whose tests depend only on $j_0,s$. Lemma~\ref{le:nonzero} bounds their total cost by $4(S+68g\kap(q))/m$, restoring the holes set aside. For each surviving pair, the fraction of translates avoiding all zero failures is at least $p_q$. Finally remove nonzero failures from the $g$ unmatched insertions. This gives
\[
 P_q\ge p_q\left(h_m-\frac4m(S+68g\kap(q))\right)-4g\kap(q)/m .
\]
Divide by $p_q$ and use $\kap(q)\le R$ and the definition of a bad hole to obtain
\begin{equation}\label{eq:cost}
 h_m\le 4(S/m+69\eta R)+10^{-5}R\eta^{1/20}.
\end{equation}

\subsection{Bounding the divisor sum}
For $d\mid q$ write $t=q/d$, $a=dj$ with $(j,t)=1$, and $E_t=\kap(t)2^{\omega(t)}$. If $d>60$, the second inequality in \eqref{eq:cond} restricts $j$ to an interval of length $m/d^2$. Its contribution, summed over these divisors, is at most
\begin{equation}\label{eq:large}
 \sum_{\substack{d\mid q\\d>60}}(m/d^2+E_{q/d})\le m/60+22\sqrt m .
\end{equation}
Indeed, $\sum_{t\mid q}E_t=\prod_{p^\nu\parallel q}(1+2\nu p/(p-1))$. After dividing each factor by $p^{\nu/2}$ the maxima over $\nu\ge0$ occur at $3,2,1,1$ for $p=2,3,5,7$, respectively, and at zero for larger primes. This follows by comparing consecutive terms, whose ratio decreases. The square of the product of the maxima is $289835/648<22^2$.

For $d\le60$ and $(j,t)=1$ write
\[
 \kap(dj)=\kap(d)J_q(j),\qquad
 J_q(j)=\prod_{\substack{p\mid j\\p\nmid q}}p/(p-1).
\]
Every prime common to $q$ and $j$ divides $d$. Take $T\ge1$ with $T^4\ge\prod_{p\nmid q}(1+f_4(p)/p)$. For a half-open interval $I\subseteq[0,m]$ of length $Y$,
\begin{equation}\label{eq:four}
 \kap(t)\sum_{\substack{j\in I,\ j\ge1\\(j,t)=1}}J_q(j)^4
 \le Y T^4+E_t U_0^4.
\end{equation}
Expand in divisors $l$ coprime to $q$. For $j=li$ count $i$ coprime to $t$ in an interval of length $Y/l$. The error is at most $2^{\omega(t)}$ for each $l$, so \eqref{eq:f} gives the assertion.

Put $b=m-dj$ and $Z_d=\theta w_d m\kap(d)$. For $0<b\le TZ_d$ the total weight is at most $TZ_d/d+E_t$. For $b>TZ_d$, \eqref{eq:cond} bounds the indicator by $J_q(j)^4(Z_d/b)^4$. On this part use
\[
 (Z_d/b)^4=T^{-4}\int_0^1\ind_{\{b\le TZ_d u^{-1/4}\}}\dd u .
\]
Keeping $b>TZ_d$ inside the integral restricts $j$ to an interval of length at most $TZ_d(u^{-1/4}-1)/d$. Apply \eqref{eq:four} and integrate. Since $\int_0^1(u^{-1/4}-1)\dd u=1/3$ and $E_t\le\sqrt{30t}$, the two parts together contribute at most
\begin{equation}\label{eq:small}
 \frac{4TZ_d}{3d}+6\sqrt m\,(1+U_0^4).
\end{equation}

For $c=(q,6)$ put $B_c=\sum_{1\le d\le60,\ (d,6/c)=1} w_d/\ph(d)$. This sum includes every possible $d\mid q$ up to $60$. The first row below uses the finite product bound for $C_4$ with the factors for $p\mid c$ removed. The last row is obtained by the indicated rational sum.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
$c$&6&3&2&1\\
\midrule
Upper bound on $\prod_{p\nmid q}(1+f_4(p)/p)$&1.726&14.666&4.062&34.526\\
Choice of $T$&1.2&2&1.5&2.5\\
Upper bound on $B_c$&2.545&1.279&2.253&1.077\\
\bottomrule
\end{tabular}
\end{center}
In every column $TB_c<3.4$. The combined error in \eqref{eq:large} and \eqref{eq:small}, divided by $m$, is at most $(22+360(1+U_0^4))/\sqrt m<10^{-4}$. This expression decreases for $\log m>7$ and at $10^{32}$ one can use $\log 10<7/3$. Summing and applying \eqref{eq:R} and \eqref{eq:cost} yields
\[
 0.38<h_m\le4\left(\frac1{60}+\frac43\theta\cdot3.4+10^{-4}
             +69\cdot10^{-5}\right)+30\cdot10^{-5}=0.34938 .
\]
This contradiction proves Proposition~\ref{pr:free}.

\begin{proof}[Proof of Theorem~\ref{th:finite}]
The case $g>0$ follows from Proposition~\ref{pr:free}, and $g=0$ gives the weak bound at $1/(Dm)$. In the latter case write $W=V/D$. Suppose there is a hole coprime to $m$ and choose the least $d=m-a$ among such holes. No $w\in W$ is congruent to $-d$ modulo $m$. Indeed the retained candidate is missing, and a matched insertion $k(m-d')$ would require $kd'=d$ by \eqref{eq:k}, contradicting minimality since $(d',m)=1$. No $w$ is zero modulo $m$ either. Choose $jd\equiv1\bmod m$. Then $jw$ avoids both $0$ and $-1$ modulo $m$, so
\[
 t=\frac{j}{Dm}+\frac{1}{2Dm\max W}
\]
gives strict success. For prime $m$ every hole is coprime to $m$, and the full progression is tight.
\end{proof}

\section{Locating a dense interval of matched holes}\label{sec:scale}
We prove \eqref{eq:inv} by contradiction. If no absolute $C$ works, we can take a sequence with $700r\le m$ and $r/(m\sqrt{\rho}+L(m))\to\infty$. Thus
\begin{equation}\label{eq:sequence}
 m\longrightarrow\infty,\qquad L(m)=o(r),\qquad \rho=o(\delta^2).
\end{equation}
All subsequent limits through Section~\ref{sec:sieve} refer to this sequence. Constants in $\ll$ are absolute unless indicated.

\begin{lemma}\label{le:g}
Along \eqref{eq:sequence}, $g=o(r)$.
\end{lemma}
\begin{proof}
Suppose $g\ge a r$ on a subsequence for some fixed $0<a\le1$. Proposition~\ref{pr:free} forces $\delta\to0$, since $\rho\to0$. Discard unmatched holes with $p_q<e^{-8}$ or $m-q<ar/4$. Each discard costs at most $g/4$ by \eqref{eq:p} and distinctness. Group the survivors into intervals $xm/2<m-q\le xm$ with $x=1,1/2,1/4,\ldots$ and $x\ge a\delta/4$. For each interval discard also
$\kap(q)>A(x/\delta)^{3/4}$. By \eqref{eq:local} and $L(m)=o(r)$ this costs at most
\[
 O\big(A^{-2}xm(\delta/x)^{3/2}\big)
   =O\big(A^{-2}r(\delta/x)^{1/2}\big).
\]
The geometric sum is $O_a(A^{-2}r)$. Fix $A$ large enough to leave at least $g/4$ holes. On these holes $\delta\kap(q)\le A\delta^{1/4}=o(1)$ and
$\lambda_0(q)/\kap(q)\ge x^{1/4}\delta^{3/4}/(2A)\gg_a\delta$. By Lemmas~\ref{le:nonzero}--\ref{le:core}, $P_q\ge h_m p_q-4\delta\kap(q)$ is bounded below by a positive constant for large $m$. Now \eqref{eq:mass} contradicts $\rho=o(\delta^2)$.
\end{proof}

\subsection{Counting choices of inverse residues}
Call a matched hole good if $p_q\ge1/2$. By \eqref{eq:p} fewer than $3g$ matched holes fail this condition when $g>0$, and none fail when $g=0$. At every matched hole use $\lambda=1/2$ from now on, and write $P_q^*$ for the success probability. Then \eqref{eq:mass} gives
\begin{equation}\label{eq:pm}
 \sum_{q\ \mathrm{matched}}P_q^*/\kap(q)\le 2m\rho .
\end{equation}
In particular the number of matched holes satisfying
\begin{equation}\label{eq:far}
 m-q\ge m/5,\qquad \kap(q)\le6
\end{equation}
is $O(g+m\rho)=o(r)$. Indeed at such a good hole \eqref{eq:matched} with $k=2$ and Lemmas~\ref{le:nonzero} and~\ref{le:prod} imply
\[
 P_q^*\ge (2\log 2-1)/8-24/700-o(1)>1/100
\]
since $(m-q)/q\ge1/4$. Apply \eqref{eq:pm} and include the exceptions to goodness.

Write $d=m-q$. For each good $q$ we consider integers $w$ and real $s$ with
\begin{equation}\label{eq:box}
 d\le w\le 11d/10,\qquad (w,q)=1,\qquad
 1\le s\le21/20,\qquad j_0\equiv w^{-1}\pmod q .
\end{equation}
These $w$ are distinct modulo $q$ and lie in $[d,m)$, even when $w\ge q$. They satisfy \eqref{eq:w}, since $w\le2d/s$. Thus all retained speeds are safe. At each $w,s$ at least half the translates $u$ avoid every failure with $h=0$.

By \emph{mass} we mean counting measure on $q,w$, ordinary length on $s$, and probability measure on $u$. This definition applies also to subsets of \eqref{eq:box}. Successful choices have total mass at most $2m^2\rho$ by \eqref{eq:pm}, since their mass at fixed $q$ is at most $\ph(q)P_q^*$. A single insertion at a fixed $q$ costs at most $4$ in mass for $h\ne0$, by Lemma~\ref{le:nonzero} after extending to all units and $1\le s\le2$ and multiplying by $\ph(q)$.

\begin{lemma}[Two types of incidence]\label{le:inc}
Suppose a matched insertion $Dka'$ with $d'=m-a'$ violates \eqref{eq:box}. There are integers $\ell,b$ such that
\begin{equation}\label{eq:ell}
 ka'=\ell w+bq,\qquad
 \left|\ell-\frac{ska'}{2m}\right|<\frac qm,\qquad
 \ell\ge1,\qquad \frac{k-3}2<\ell<1+\frac{21k}{40}.
\end{equation}
If $b\ge k$, then $d'<4d/5$. If $b<k$, then
\begin{equation}\label{eq:other}
 2\le k\le4,\qquad b=\ell=k-1,\qquad
 ka'=(k-1)(q+w),\qquad k\mid q+w,\qquad d'>m/5 .
\end{equation}
\end{lemma}
\begin{proof}
Take $\ell=h/D$ in \eqref{eq:h} and multiply its congruence by $w$. The integer $\ell$ is nonzero and greater than $-1$. The bounds follow from $(k-1)m<ka'<km$. Rearranging gives
\begin{equation}\label{eq:b}
 kd'=kd-\ell w+(k-b)q .
\end{equation}
Since $\ell>k/5$ (use $\ell\ge1$ for $k\le4$), $b\ge k$ gives the first conclusion.

For $b<k$, $kd'<m$ forces $\ell w>(k-1)d$. This is impossible for $k\ge5$ since $(11/10)(1+21k/40)\le k-1$. For $k\le4$, $(11/10)(k-2)\le k-1$ gives $\ell\ge k-1$. The only possibility with $\ell>k-1$ is $k=\ell=2$. Then $2a'\le2w+q\le8m/5$ and \eqref{eq:ell} implies $\ell<1+(21/20)(4/5)<2$. Hence $\ell=k-1$. If $b\le k-2$ we would have $kd'\ge m+q-3d/10>m$. Thus $b=k-1$, and $kd'\ge m-3d/10>17m/20$. This gives \eqref{eq:other}.
\end{proof}

\subsection{An inequality at every scale}
For $0<x\le1/2$ put
\[
 U(x)=\frac1m\#\{q\ \mathrm{good}:m-q\le xm\},\qquad y=y(x)=U(x)-U(x/2).
\]
We have $U(x)\le\min(x,\delta)$ and $U(1/2)=(1-o(1))\delta$. Consider $x\ge a\delta$ for any fixed $a>0$. We claim that, with an absolute constant $C_0$,
\begin{equation}\label{eq:scale}
 \sqrt{x}\,y^{3/2}\le C_0\big(y U(4x/5)+y\eta+\rho+y L(m)/m\big).
\end{equation}
The inequality holds uniformly on these scales once $m$ is sufficiently large depending on $a$ and the sequence.

Indeed, assume $y>0$. By \eqref{eq:local}, at least $ym/2$ good holes in $xm/2<d\le xm$ satisfy $\kap(q)\le C_1'\sqrt{x/y}$ for an absolute $C_1'$. Restrict \eqref{eq:box} by $(q+w,6)=1$. For $p=2,3$ the forbidden residue is already excluded when $p\mid q$ and is a single further restriction otherwise. Hence there are at least $d/(30\kap(q))-O(2^{\omega(q)})$ choices of $w$ per selected hole by inclusion-exclusion. Including the interval for $s$ and the allowed translates, the mass is at least $c_0m^2\sqrt{x}\,y^{3/2}-O(ym L(m))$ with $c_0>0$ absolute. The restriction rules out \eqref{eq:other}, so the only interfering matched insertions come from $d'<4xm/5$. There are at most $mU(4x/5)+3g$ of these. Include the $g$ unmatched insertions and charge at most $4$ per insertion per modulus, since zero failures were already removed. Adding $2m^2\rho$ for successes proves \eqref{eq:scale}.

\begin{lemma}[A dense scale]\label{le:dense}
There is an absolute $c_*>0$ with the following property. Fix any $x_0=(4/5)^N/2$ for an integer $N\ge0$. For all sufficiently large $m$ there is $x\le x_0$ with
\[
 x\asymp_{x_0}\delta,\qquad y(x)\ge c_* x .
\]
\end{lemma}
\begin{proof}
Since $y\le\delta$, the last three terms on the right of \eqref{eq:scale} contribute $o(\delta^2)$ uniformly, by \eqref{eq:sequence} and Lemma~\ref{le:g}. First $U(x_0)\ge c_1\delta$ for some $c_1>0$ depending on $x_0$. To see this, start at $1/2$ and descend $N$ times from $x$ to $4x/5$. If $y<U(x)/2$ then $U(4x/5)\ge U(x)/2$. Otherwise, assuming $U(x)\gg_{x_0}\delta$, the left side of \eqref{eq:scale} is at least $y^2\gg_{x_0}\delta^2$. Absorb the error to get $U(4x/5)\gg\sqrt{xy}\ge y$.

Next take $x=x_0 2^{-j}$. On the scales $x>A\delta$, $A\ge1$, \eqref{eq:scale} and $U\le\delta$ give
\[
 y\ll \delta^2/x+\delta^{4/3}x^{-1/3}.
\]
Indeed either $y\delta$ or $\delta^2$ dominates the upper bound. Summing the two geometric series costs $O(\delta(A^{-1}+A^{-1/3}))$. Choose $A$ so large that this is at most $c_1\delta/2$. At the first scale $x'\le A\delta$ we have $U(x')\ge c_1\delta/2$, also if $x'=x_0$.

Finally halve $x'$ until $y(x)\ge U(x)/4$. This must happen within $J$ steps if $(3/2)^J>2A/c_1$. Otherwise $U(x'/2^J)>(3/4)^J c_1\delta/2>x'/2^J$. At the first such $x$, both $x$ and $y$ are bounded below by positive multiples of $\delta$ depending only on $x_0$. All uses of \eqref{eq:scale} are thus valid with fixed lower cutoffs. Absorbing the error once more gives
$\sqrt{xy}\le2C_0 U(4x/5)\le8C_0 y$. Hence $c_*=(8C_0)^{-2}$ works independently of $x_0$.
\end{proof}

\section{A sieve on two integers}\label{sec:sieve}
Let $K\ge12$ be a large fixed integer. Choose $x_0=(4/5)^N/2<1/(2K)$ and take the scale in Lemma~\ref{le:dense}. In particular
\begin{equation}\label{eq:fixed}
 x\le x_0,\qquad xm\asymp_{x_0} r,\qquad y\ge c_*x .
\end{equation}
By \eqref{eq:local} there are at least $c_*xm/2$ good holes on this scale with $\kap(q)\le C_2'$ for an absolute $C_2'$. All constants in the main terms below are independent of $K$ and $x_0$.

\subsection{The surviving mass}
For these holes start afresh from \eqref{eq:box}. Exclude all primes $p\le K$ from $w$ and all odd primes $p\le K$ from $q+w$. In particular we now allow $q+w$ to be even. Including $(w,q)=1$, the density of allowed residue classes is at least
\[
 \frac{1}{2\kap(q)}\prod_{3\le p\le K}\left(1-\frac2p\right)\gg K^{-2/3},
\]
where the product runs over primes. For $p\mid q$ the two forbidden classes coincide. For the last bound, the logarithm of the product is $-2\sum_{3\le p\le K}1/p+O(1)$. The contribution from $p\ge5$ to the sum is at most the harmonic sum over integers coprime to $6$, which is $(\log K)/3+O(1)$ by inclusion-exclusion. Counting on the interval for $w$ costs an error $O_K(2^{\omega(q)})$ by inclusion-exclusion, hence $o(xm)$ for fixed $K,x_0$.

\newpage
Also remove $w$ with
$\sum_{p>K,\ p\mid q+w}1/(p-1)>\log 2$.
There are $O(xm/K+\log(2m))$ of them per modulus, by summing $(xm/p+1)/(p-1)$ over $K<p\le2m$. The remaining $w$ satisfy $\kap(q+w)\le4$, allowing a factor two at the prime two. Since $K^{-1}=o(K^{-2/3})$ as $K$ grows, for sufficiently large fixed $K$ and then large $m$ each selected modulus retains $\gg xmK^{-2/3}$ choices. Denote by $\mathcal M$ the resulting mass after removing all violations with $h=0$. Including the interval for $s$ and at least half the translates gives, for an absolute $c_2>0$,
\begin{equation}\label{eq:lower}
 \mathcal M\ge c_2 m^2x^2K^{-2/3}.
\end{equation}

Successes contribute at most $2m^2\rho=o(m^2x^2)$. Unmatched insertions cost at most $4g$ per modulus, again $o(m^2x^2)$ in total. In \eqref{eq:other} only $k=2,4$ remain, and $a'$ divides $(k-1)(q+w)$, so $\kap(a')\le\kap(k-1)\kap(q+w)\le6$. These holes satisfy \eqref{eq:far}, hence number $o(r)$. Charging at most $4$ per modulus for each gives another $o(m^2x^2)$.

If $b\ge k$ and $k\le K$, \eqref{eq:b} implies $0\le b-k\le Kx/(1-x)<1$. Thus $b=k$, and $k\mid\ell w$ implies $k\mid\ell$ by the sieve on $w$. Now $kd'=kd-\ell w\le0$, a contradiction.

\subsection{Summing the large multipliers}
It remains to consider $k>K$, $b\ge k$. By Lemma~\ref{le:inc}, $d'<xm$. Fix one insertion $Dka'$. We have
\[
 k/3\le\ell\le k,\qquad 0\le b-k\le kx/(1-x),\qquad b\asymp k.
\]
At fixed $\ell$, the allowed length in $s$ is at most $4q/(ka')\le8/k$. At fixed $b,\ell$, any two distinct solutions of $ka'=\ell w+bq$ have their $q$ coordinates separated by at least $\ell/(b,\ell)$. Thus there are at most $1+3xm(b,\ell)/k$ pairs $(q,w)$. If $\tau(b)$ counts positive divisors, then
\[
 \sum_{\ell\le k}(b,\ell)\le\sum_{a\mid b}a\lfloor k/a\rfloor\le k\tau(b)\ll k^{5/4}.
\]
The bound $\tau(b)\ll b^{1/4}$ follows from $\nu+1\le p^{\nu/4}$ for $p\ge16$, with a bounded factor for each smaller prime. Summing over $\ell,b$ and integrating in $s$, the cost of this insertion is
\begin{equation}\label{eq:onecost}
 \ll (kx+1)(1+xm k^{-3/4}).
\end{equation}
The factor $1/k$ from the length in $s$ is essential here.

For the insertions being counted, $d'$ are distinct positive integers with $d'<\min(xm,m/K)$ and $k<m/d'$. Consequently
\[
 \sum 1\le xm,\quad \sum k\ll m\log(2m),\quad
 \sum k^{1/4}\ll m K^{-3/4},\quad
 \sum k^{-3/4}\le xm K^{-3/4}.
\]
The third bound follows by summing $(m/d')^{1/4}$ for $d'<m/K$. Hence \eqref{eq:onecost} gives a total cost
\[
 \ll xm\log(2m)+x^2m^2K^{-3/4}.
\]
The first term is $o(m^2x^2)$ by \eqref{eq:sequence} and \eqref{eq:fixed}. Comparing with \eqref{eq:lower} and letting $m$ tend to infinity for fixed $K$ gives
$c_2 K^{-2/3}\le C_3 K^{-3/4}$ with $C_3$ absolute. We could choose $K$ arbitrarily large before fixing $x_0$ and passing to the limit. This contradiction proves \eqref{eq:inv}.

\newpage
\section{Examples and the small-distance obstruction}\label{sec:examples}
\subsection{An upper bound of quadratic order}
For $1\le r\le m/700$ take
\[
 V=D\big([m-r-1]\cup\{2q:m-r\le q<m\}\big).
\]
There are exactly $r$ replacements. By invariance of normalized measure under multiplication by $D$ it suffices to take $D=1$. At a strict time $t$ choose the least $1\le q<m$ with $\|qt\|\le1/m$, which exists by the pigeonhole argument. Then $q\ge m-r$ and
\[
 qt=j+\sigma s,\qquad \sigma\in\{-1,1\},\qquad 1/(2m)<s\le1/m,
\]
because $2q\in V$. Minimality implies $(j,q)=1$, since any common factor could be divided out. Fix $q,\sigma$ and take $1\le w<q$ with $wj\equiv-\sigma\bmod q$. If $w\le m-r-1$ then $1/m<\|wt\|\le(1-ws)/q$, forcing $w<2(m-q)$. Otherwise $w\ge m-r$. With $d=m-q$ this gives at most $(2d-1)+(r-d)=r+d-1$ possible $w$, each determining $j\bmod q$. For each sign and numerator the interval has length at most $1/(2mq)$. Thus
\[
 \rho\le\sum_{d=1}^r\frac{r+d-1}{m(m-d)}
 \le\frac{3r^2-r}{2m(m-r)}\le 2\delta^2 .
\]
Together with \eqref{eq:inv} this gives the claimed order of the infimum.

\subsection{One matched hole}
The same inverse residue count gives an exact formula in the one-hole case. Its vanishing condition agrees with Goddyn and Wong~\cite[Theorem 2.3]{GW}. Compare also the description of uncovered intervals by Zhang~\cite[Section 2]{Z}.

\begin{proposition}\label{pr:single}
Let $a=m-d$, $1\le d<m/2$, $2\le k<m/d$, and
$V=D(([m-1]\setminus\{a\})\cup\{ka\})$. Put $\mathcal W=\{w\in\Z:d\le w<kd,\ (w,a)=1\}$. Then
\[
 \rho_m(V)=\frac{2}{ma}\sum_{w\in\mathcal W}\left(\frac dw-\frac1k\right),
 \qquad
 M(V)=\max\left(\{1/m\}\cup\left\{\frac{k}{ak+w}:w\in\mathcal W\right\}\right).
\]
\end{proposition}
\begin{proof}
Reduce to $D=1$. The time $1/m$ gives the weak bound since $0<kd<m$. At any strict time $\|at\|\le1/m$ by the pigeonhole argument, and $\|at\|>0$ since $ka$ is present. Reflecting $t$ if necessary, write $at=j+s$ with $0<s\le1/m$. We have $(j,a)=1$, since otherwise the retained index $a/(j,a)$ violates the bound.

Let $w\in[d,m)$ represent $-j^{-1}$ modulo $a$. For each retained $i$ we have $is<1$ and $ij\not\equiv0\bmod a$. Residues from $1$ to $a-2$ yield distance at least $1/a$. Among residues $a-1$ the minimum is $(1-ws)/a$ because $w$ is the largest representative. The inserted speed has phase $ks\le1-1/m$. Since $w\ge d$, strict success is therefore equivalent to
\[
 1/(km)<s<d/(mw).
\]
The nonempty intervals correspond bijectively to $\mathcal W$ for each sign. Divide their lengths by $a$ and double to get the measure. Within each interval the minimum is at most $\min(ks,(1-ws)/a)$ and attains its peak at $s=1/(ak+w)$, where $ks<1/a\le1/2$. Indeed, $w<kd$ and $w\ge d$ put this point strictly between the two endpoints. This gives the maximum.
\end{proof}

For example, with $d=k=2$ and $m\ge6$ the candidates are $2,3$, so the set is tight precisely when $6\mid m-2$. Taking $d=1$, $k=2$ gives $\rho=1/(m(m-1))$. This illustrates why matching every hole suffices for the weak inequality but does not determine the strict measure.

\newpage
\section{A consequence at height two after dilation}\label{sec:long}
The following consequence uses the external stability theorem of Dumitru and Nacu. Its constant is qualitative.
\begin{corollary}\label{co:long}
There are absolute $\xi>0$ and $m_0$ such that, if $m\ge m_0$ and $|V\setminus D[2m]|\le\xi m$ for a positive integer $D$, then $M(V)\ge1/m$. If some speed is not divisible by $D$, then $M(V)>1/m$.
\end{corollary}
\begin{proof}
If the statement fails, take a sequence of failures with $m\to\infty$ and $s=|V\setminus D[2m]|=o(m)$. In both types of failure $\rho_m(V)=0$. Divide the inliers by $D$ and complete them to a set $W\subseteq[2m]$ of $m-1$ distinct speeds. Then
\[
 \rho_m(W)=\rho_m(DW)\le\rho_m(V)+2s/m=o(1).
\]
Indeed each discarded speed removes an obstruction of measure at most $2/m$. By~\cite[Theorem 1.2]{DN} there is $e\in\{1,2\}$, possibly varying along the sequence, with $|W\setminus e[m-1]|=o(m)$. Thus $|V\setminus De[m-1]|\le s+o(m)=o(m)$. Apply Theorem~\ref{th:finite} at step $De$. A speed indivisible by $D$ is also indivisible by $De$, which gives the required contradiction in both cases.
\end{proof}

The hypotheses above impose proximity to a progression or to a longer dilated interval. Whether an arbitrary counterexample to the lonely runner conjecture must have such structure remains open. A more local question is how far the error term $L(m)$ in \eqref{eq:inv} can be reduced.


\begin{thebibliography}{9}
\bibitem{A}
A.~Alvarez, \emph{Tight lonely runner sets near the consecutive speeds}, Palomar project PALOMAR-2026-12-13-000014 (2026).
\href{https://github.com/Gusanidas/lonely-runner-classification/tree/05bdb432f9f07084948ce632e833b5ee309d1049}{Version 1} and
\href{https://github.com/Gusanidas/lonely-runner-classification/blob/b77cb0f06523976f3d42c71545c3163dce3c2b1d/README.md}{version 2 project statement}.

\bibitem{DN}
B.~Dumitru and M.~Nacu, \emph{The lonely runner conjecture for speeds slightly above twice the number of runners}, \href{https://hexagonmath.org/2612.01658v1}{Hexagon 2612.01658v1} (2026), also \href{https://arxiv.org/abs/2612.35780}{arXiv:2612.35780}.

\bibitem{GW}
L.~Goddyn and E.~B.~Wong, \emph{Tight instances of the lonely runner}, Integers \textbf{6} (2006), A38.
Archived at \href{https://zenodo.org/records/8275490}{doi:10.5281/zenodo.8275490}.

\bibitem{P}
L.~Pezzullo, \emph{Least denominators of lonely times near dilated arithmetic progressions}, \href{https://hexagonmath.org/2612.04257v1}{Hexagon 2612.04257v1} (2026).

\bibitem{Z}
Y.~Zhang, \emph{Tight instances of the Lonely Runner Conjecture: one-entry modifications and the growth of speeds}, \href{https://arxiv.org/abs/2608.13599v3}{arXiv:2608.13599v3} (2026).
\end{thebibliography}
\end{document}